\documentclass[11pt,a4paper]{article}

\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=160mm,textheight=241mm,headheight=14pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,tikz,fancyhdr}
\definecolor{ink}{HTML}{16304B}
\definecolor{sea}{HTML}{006965}
\definecolor{clay}{HTML}{AB4124}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={Monodromy and Braids of Global Bethe Minima},
 pdfauthor={Yusuke Watanabe},
 pdfsubject={Real continuation of optimal phases in finite Ising models}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\atanh}{arctanh}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\wind}{wind}
\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ind}{ind}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\FB}{F_{\mathrm B}}
\newcommand{\obs}{\mathcal Q}
\newcommand{\exchanges}{\Gamma}
\newcommand{\Csep}{C_{\mathrm{sep}}}
\newcommand{\Call}{C_{\mathrm{all}}}
\newcommand{\calM}{\mathcal M}
\newcommand{\UConf}{\operatorname{UConf}}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\ii}{\mathrm i}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{19}{23}\selectfont\bfseries\color{ink}
Monodromy and Braids of Global Bethe Minima\par}
\medskip
{\large Yusuke Watanabe}
\end{center}

\begin{abstract}
The global minima of the Bethe free energy can exchange places
as the external fields traverse a loop. For every $r\ge3$ we
construct a finite simple bipartite Ising graph with fixed couplings
in $\{-1,1\}$ on which the magnetizations of two fixed vertices
trace every braid on $r$ coexisting global minima. The two vertices
serve as observations, while fields may vary throughout the graph.
All $r$ minima remain nondegenerate and attracting for undamped
synchronous belief propagation. For $r=3$ a graph with 90 vertices
realizes all braids with seven positive fixed points and no other
local minima. The coexistence component has arbitrarily small
neighbourhoods in which the fields with exactly $k$ global minima
form a path connected set for each $1\le k\le r$.
A loop exchanging two phases has infinite order in first homology
while the observations stay distinct. The parity of the braid records
the change of orientation of the coexistence manifold. Once observed
values may coincide, the constructed exchanges generate a copy of
$S_r$ in the fundamental group and split the phase monodromy.
Conversely, balanced signs or cycle rank at most three preclude
phase exchange on connected graphs.
\end{abstract}
\section{Introduction}

Suppose a finite Ising model has three global Bethe minima.
Choose one, vary the external fields continuously, and return to
the initial fields. Along the way require that exactly three
global minima coexist and that their Hessians stay positive definite.
Does the chosen minimum come back to itself?

On a connected graph with strictly positive couplings the answer
is yes. Sorting the magnetization at any vertex labels the three
minima. On a suitable signed graph, two circuits based at the same
field can exchange the first two minima and the last two minima,
respectively. Performing the circuits in different orders then
gives different answers.
Even an observer who knows the entire field vector cannot give
the minima consistent continuous labels.

There is a consequence for the phase diagram near coexistence.
A small transverse disc through a three-phase field has three
sectors, each with a different unique minimizer. In our examples
one can go from any sector to either of the others without crossing
a tie, by leaving the disc and following the coexistence manifold
at a small distance (Figure~\ref{fig:fan} and
Corollary~\ref{cor:sectors}).

We use the Ising weight
\[
 \exp\left(\sum_{e=ij\in E}J_e s_i s_j+\sum_{i\in V}h_i s_i\right),
 \qquad s_i\in\{-1,1\}.
\]
A \emph{phase} throughout this paper is a global minimizer of the
Bethe free energy on the closed local polytope. The finite Gibbs law
itself is unique. A \emph{positive fixed point} of belief propagation
(BP) has strictly positive message ratios. Its magnetizations may
have either sign. Section~\ref{sec:coordinates} gives the polytope
and the update equations. A fixed point is \emph{nondegenerate} if the
Bethe Hessian on the affine constraint space is nonsingular.
Equivalently, the derivative of BP has no eigenvalue one
(Section~\ref{sec:dynamics}). When all positive fixed points are
nondegenerate, we record their counts in the index polynomial
\[
 \calM(q)=\sum_{b}q^{\ind(b)},
\]
where $b$ ranges over the corresponding stationary beliefs.
The index counts negative eigenvalues of this constrained Hessian.
We call a fixed point \emph{attracting} if
the derivative of undamped synchronous BP has spectral radius less
than one in message ratios.

\subsection{Main results}

Fix $J$. At a field with exactly $r$ phases, all nondegenerate, continue
them locally as stationary points with values $E_1,\ldots,E_r$.
Coexistence is \emph{transverse} if
$(E_a-E_r)_{a<r}$ has differential of rank $r-1$ in the allowed
field variables. We use the full field space unless an affine
family is specified.
The locus of such fields is locally a real analytic manifold of
codimension $r-1$. The phases form an $r$-sheeted covering there.
Following them around loops gives the \emph{monodromy} homomorphism
into the symmetric group $S_r$, defined up to relabelling.

Write $\mathcal A_r(J)$ for the part of the transverse $r$-phase
locus where \emph{all} positive fixed points are nondegenerate
and every phase is attracting. This is relatively open by local
continuation and compactness (Section~\ref{sec:geometry}). We write
$\Delta$ for the maximum vertex degree.

\begin{mainthm}[Permutation of global minima]\label{thm:permutation}
For each $r\ge3$ there is a connected simple bipartite graph with
fixed $J_e\in\{-1,1\}$ and a connected component $C$ of
$\mathcal A_r(J)$ on which the $r$ phases have monodromy $S_r$.
The graph has
\begin{equation}\label{eq:size}
 |V|=(r+1)(r+10),\qquad |E|=2(r+1)(r+6),\qquad
 \Delta\le 3+2\lceil r/4\rceil .
\end{equation}
One can take $\calM(q)=(2+q)^r$ throughout $C$.
For $r=3$ one can instead take $\calM(q)=3+3q+q^2$
with the same size bounds. In this case every local minimum is global.
\end{mainthm}

In the case $\calM(q)=3+3q+q^2$, the two generating loops act by the
same transpositions on the three minima and on the three index-one
saddles. The index-two point is fixed.
Start BP at a phase and take one synchronous step
per field increment along a sufficiently fine uniform subdivision
of the loop. Holding the field fixed at the end then gives
convergence to the permuted phase
(Proposition~\ref{prop:tracking}).

A permutation forgets how the phases passed one another.
For fixed vertices $v_1,v_2$, measure a phase $b$ by
\[
 \obs(b)=m_{v_1}(b)+\ii m_{v_2}(b),\qquad \ii^2=-1 .
\]
Where these values are distinct, the phases give a point of
$\UConf_r(\C)$, the space of unordered configurations of $r$
distinct points of the plane. Its fundamental group is the braid
group $B_r$. A circuit of fields now gives a braid.

\begin{mainthm}[Two observed spins]\label{thm:braid}
For each $r\ge3$ there is a connected simple bipartite graph with
fixed $J_e\in\{-1,1\}$, two fixed vertices and a base field $h_*$
in $\mathcal A_r(J)$ where $\obs$ separates the $r$ phases.
Let $\Csep$ be the connected component through $h_*$ of the subset
of $\mathcal A_r(J)$ where this separation holds.
The homomorphism
\[
 \beta:\pi_1(\Csep,h_*)\longrightarrow B_r,\qquad
 [\ell]\longmapsto [\,t\mapsto\{\obs(b): b\text{ is a phase at }\ell(t)\}\,],
\]
for loops $\ell:[0,1]\to\Csep$ is onto. Throughout $\Csep$
one can take $\calM(q)=(2+q)^r$, or, for $r=3$,
$\calM(q)=3+3q+q^2$. In both cases
\[
 |V|=(r+3)(r+12),\qquad |E|=2(r+3)(r+8),\qquad
 \Delta\le 3+2\lceil (r+2)/4\rceil .
\]
\end{mainthm}

Here are the two constructions with seven positive fixed points.
In each, the three global minima exhaust the local minima.
\begin{center}
\begin{tabular}{@{}lcccl@{}}
\toprule
Construction & Vertices & Edges & Degree bound & Action realized\\
\midrule
Theorem~\ref{thm:permutation} & 52 & 72 & 5 & All permutations of the phases\\
Theorem~\ref{thm:braid} & 90 & 132 & 7 & All braids of the observed phases\\
\bottomrule
\end{tabular}
\end{center}

Two real observations suffice in Theorem~\ref{thm:braid}.
A continuous scalar observation separating the phases would order
them globally, which is impossible even if it depends on the field.

\paragraph{Allowing collisions (Theorem~\ref{thm:split} in Section~\ref{sec:collisions}).}
Let $\Call$ be the component of $\mathcal A_r(J)$ through the same
$h_*$. Two different phases may now give the same observation.
The square of each of our adjacent exchanges has infinite order
in $H_1(\Csep;\Z)$ and contracts in $\Call$. In fact the specified
exchanges generate a copy of $S_r$ in $\pi_1(\Call,h_*)$ on
which phase monodromy is an isomorphism.

The next result bounds how many independent field controls are
needed. The two vertices in Theorem~\ref{thm:braid} specify where
we observe the system. Fields at other vertices can vary as well.

\begin{mainthm}[Obstructions]\label{thm:obstructions}
Consider a connected loopless graph, allowing parallel edges as separate
factors. Keep the couplings nonzero with fixed signs, and allow their
magnitudes and the fields to vary. On any family with a constant finite
number of nondegenerate phases and no other phases, the phase
monodromy is trivial in either of the following cases.
\begin{enumerate}
\item The signs are balanced, meaning that vertex spin reversals can
make every coupling positive.
\item Deleting some vertex leaves a pseudoforest, meaning that each
remaining component has at most one cycle. This holds whenever
$|E|-|V|+1\le3$.
\end{enumerate}
For any signs, fix the couplings and restrict to fields
$h=h^0+Lu$ with $u$ in an open subset of $\R^d$ and $\rank L=d$.
On an $r$-phase locus transverse in these controls, i.e.\
$\rank D_u(E_a-E_r)_{a<r}=r-1$, an odd permutation or a
nonabelian monodromy image requires $d\ge r+1$.
\end{mainthm}

\subsection{The construction in brief}

In a fixed system of coordinates it is easy to arrange $r$ equal
minima. For example, the polynomial
\begin{equation}\label{eq:prototype}
 V_\eps(X)=\frac14\sum_{j=1}^r(X_j^2-1)^2+
 \frac{\eps}{2}\biggl(\sum_{j=1}^r X_j-(r-2)\biggr)^2,\qquad \eps>0,
\end{equation}
vanishes precisely at the sign vectors with one negative coordinate.
A symmetry of this polynomial permutes the minima. To make that
permutation by continuation we need a path in a fixed physical
system, with the very same fields at its two ends.

We realize the coordinates by nearly critical copies of $K_4$.
One extra copy lets a coordinate move out of the way while two
coordinates exchange places. A positive and a negative edge between
each pair of copies give independent control of the quadratic form.
The quartic part changes along the path. After rescaling, the change
is small enough to preserve the critical points but can still split
their values. We restore equality by solving $r-1$ equations in
external fields. Uniqueness of this correction makes the physical
parameters agree exactly at the ends of each path. Two more copies
of $K_4$ allow us to prescribe the planar motion of the observed
magnetizations to higher accuracy than the distance between them.
Finally, subdivision transfers every change in coupling to fields.

When the observations may coincide, we can deform the exchange
paths until their frames have nonnegative entries. The space of
all such ordered orthonormal frames is homeomorphic to the graph
homomorphism complex $\operatorname{Hom}(K_r,K_{r+3})$. Its simple
connectivity \cite[Proposition~4.5]{bk} will give the relations
among the exchanges.

The construction is an existence proof for each fixed $r$.
It gives no numerical field ranges or uniform bound on the number
of updates needed for tracking.

\subsection{Related work}

\paragraph{Bethe minima and BP.}
The correspondence between positive BP fixed points and interior
Bethe stationary points, and the exclusion of boundary minima
for positive factors, are classical \cite[Theorem~2 and
Proposition~6, MERL version]{yfw}. For binary pair interactions
Welling and Teh \cite[Lemma~1]{wt} eliminated the pair marginals
at fixed singleton marginals. Weller and Jebara computed second
derivatives of the reduced objective and proved submodularity
of its discretizations on attractive edges \cite[Theorems~7--8]{wj13}.
We use magnetizations as coordinates and give the reduction in
Lemma~\ref{lem:reduction} to keep track of index and nullity.

Polynomial continuation can find multiple fixed points for a
given model \cite{knoll}. The signed-graph classification in
\cite[Theorem~3]{signed} concerns uniqueness for all parameters
of prescribed signs. Our question is whether the graph provides
consistent labels when several optima coexist.
A Bethe minimum can be unstable under BP \cite{heskes,wf}.
We use the graph zeta identity of Watanabe and Fukumizu \cite{wf}
to check stability in all message directions.

\paragraph{Coexistence and continuation.}
In the language of singularity theory, parameters with several
global minima lie in a Maxwell set \cite{sedykh}.
Real monodromy of nonsingular solutions on a regular parameter
component is discussed by Hauenstein and Regan \cite[Section 3.1]{hr}.
Here the selected solutions are precisely the global minima on a
coexistence manifold. A covering of these minima can persist even
when other stationary points are degenerate.

For comparison, take a complex polynomial $P(z)=z^r-rz$.
The $r-1$ critical values are distinct, so the roots of $P(z)=w$
trace all braids as $w$ moves off the critical values
\cite[Theorem 1]{kulikov}. These roots are exactly the nondegenerate
global minima of $|P(z)-w|^2$ for such $w$. In that example $r$ values agree automatically under two real
controls. In fact the critical values of the minima are identically
zero, so the differential of their differences has rank zero.
For the Ising systems in our construction it has rank $r-1$.

Earlier work of the author treated the topology of the full BP
response to varying fields \cite{response} and continuous separation
of Bethe minima over an interaction box \cite{separation}.
Here we keep one coupling vector and follow the global minima
over a transverse coexistence locus. The proofs below include the
one-vertex separation argument.

\paragraph{Organization.}
Section~\ref{sec:geometry} proves Theorem~\ref{thm:obstructions}.
Sections~\ref{sec:blocks} and~\ref{sec:loops} construct the
potentials and the field loops. Section~\ref{sec:dynamics}
proves attraction, completes Theorems~\ref{thm:permutation}
and~\ref{thm:braid}, and describes tracking and the nearby phase
diagram. Section~\ref{sec:collisions} proves Theorem~\ref{thm:split}.

\section{Coexistence and obstructions to exchange}\label{sec:geometry}

\subsection{Positive fixed points in magnetization coordinates}\label{sec:coordinates}

Write $d_i$ for the degree of $i$, counting parallel edges. A point
$b$ of the local polytope consists of probability distributions
$b_i$ on spins and $b_e$ on spin pairs, with the two marginals of
$b_e$ equal to $b_i,b_j$ for $e=ij$. With $\Ent$ the entropy in nats
and $m_i=\mathbb E_{b_i}s_i$, the objective is
\begin{equation}\label{eq:bethe}
 \FB(b)=-\sum_{e=ij}J_e\mathbb E_{b_e}s_i s_j-h\tr m
 -\sum_e \Ent(b_e)+\sum_i(d_i-1)\Ent(b_i).
\end{equation}
All parameters are finite and real. There are no self-loops.
Write $z_{i\to j}$ for half the log ratio of the message sent
through $e$ to $j$, suppressing the edge label when unambiguous.
The simultaneous update is
\begin{equation}\label{eq:bp}
 T(z)_{i\to j}=g_{J_e}\biggl(h_i+\sum_{f\ni i,\,f\ne e}z_{f\to i}\biggr),
 \qquad g_J(x)=\atanh(\tanh J\tanh x).
\end{equation}
Here $z_{f\to i}$ denotes the message arriving at $i$ along $f$.
Only the reverse arc of the very same factor is excluded.
The map is analytic on the entire real message space, and
$|T(z)_{i\to j}|\le |J_e|$. The coordinate change from $z$ to
positive ratios is $z\mapsto \exp(2z)$ componentwise. Its derivative
conjugates the two update Jacobians at a fixed point, preserving
the multipliers.

\begin{lemma}[Reduction]\label{lem:reduction}
Every local minimum of \eqref{eq:bethe} is interior. Eliminating the
edge beliefs at fixed $m\in(-1,1)^V$ gives an analytic function
\[
 F_{J,h}(m)=\Psi_J(m)-h\tr m.
\]
Its critical points correspond bijectively to positive BP fixed
points. Elimination preserves the index and nullity.
Set $D_i=1-m_i^2$, $D_m=\diag(D_i)$, and let $\beta_e$ be the
correlation coefficient of the optimizing pair on $e$. Then
\begin{equation}\label{eq:hess}
 D_m^{1/2}\nabla^2 F_{J,h}(m)D_m^{1/2}
 = I+\sum_{e=ij}\frac{1}{1-\beta_e^2}
 \begin{pmatrix}\beta_e^2&-\beta_e\\-\beta_e&\beta_e^2\end{pmatrix}_{ij}.
\end{equation}
The subscript inserts the block at vertices $i,j$, with zeros elsewhere.
We have $|\beta_e|<1$ and $\sgn\beta_e=\sgn J_e$.
\end{lemma}

\begin{proof}
If a vertex spin is deterministic, flip it with probability $p$
in its belief and in each incident pair belief. The entropy of
each affected belief increases by the binary entropy $H_2(p)$.
Thus \eqref{eq:bethe} decreases by $H_2(p)+O(p)$ for small $p>0$.
If both vertex marginals are positive and an edge has a zero cell,
mix its table with the product of its marginals in proportion $p$.
The entropy gain is $-a p\log p+O(p)$, where $a>0$ is the product
mass on the zero cells. This also lowers the objective.

For fixed interior means, the unique minimizing table on $e$ is
proportional to
\[
 \exp(J_e s_i s_j+x_{i,e}s_i+x_{j,e}s_j).
\]
Indeed, negative entropy is strictly convex and the multipliers
for the means give this form. The covariance matrix of the two
spins is positive definite, so the multipliers are analytic in the
means and in $J_e$. The sign of the covariance follows from the
odds ratio $\exp(4J_e)$. The minimized edge term is the Legendre
transform of the pair log partition function in the two fields.
Its gradient consists of the two multipliers, and its Hessian is
the inverse covariance. Adding the vertex entropies gives
\eqref{eq:hess}. The edge directions eliminated have positive
definite Hessian, so the Schur complement preserves index and
nullity.

Put $a_i=\atanh m_i$. Summing the pair over $s_j$ gives
$a_i=x_{i,e}+g_{J_e}(x_{j,e})$. Hence
\begin{equation}\label{eq:fieldmap}
 (\nabla\Psi_J)_i=\sum_{e\ni i}x_{i,e}-(d_i-1)a_i
 =a_i-\sum_{e=ij\ni i}g_{J_e}(x_{j,e}).
\end{equation}
At a critical point set $z_{i\to j}=g_{J_e}(x_{i,e})$.
Equation \eqref{eq:fieldmap} gives exactly the cavity fields in
\eqref{eq:bp}. Conversely, a fixed point gives
$a_i=h_i+\sum_{e\ni i}z_{e\to i}$ and
$x_{i,e}=a_i-z_{e\to i}$, recovering these same tables and
stationarity equations.
\end{proof}

At zero magnetization $\beta_e=\tanh J_e$.
For compact parameter sets all stationary magnetizations stay a
uniform distance from the boundary, by \eqref{eq:bp} and the formula
for $a_i$. Thus on the open locus where every stationary point is
nondegenerate they form a finite covering. Indeed the fibre is
compact and discrete, the implicit function theorem gives local
branches, and compactness excludes additional branches nearby.
Indices are constant along each continuation.

\subsection{The covering of global minima}

Here we only require nondegeneracy at the global minima.
At a parameter with exactly $r$ of them, take disjoint small
neighbourhoods in the local polytope in which the corresponding
stationary branches are unique. The minimum over the compact
complement exceeds the global value by a positive amount. This
gap persists locally, so every nearby global minimizer belongs to
one of the $r$ branches. On a parameter set with exactly $r$ phases
all branches must therefore remain global. This proves the covering
assertion even if a higher stationary value is degenerate.

For affine fields $h=h^0+Lu$, where $u$ ranges over an open subset
of $\R^d$ and $\rank L=d$, write $m_a$ for the magnetization vector
of phase $a$. Introduce
\[
 W_r=\{x\in\R^r:\one\tr x=0\},\qquad
 \Pi_r=I-\one\one\tr/r,\qquad \bar m=r^{-1}\sum_a m_a .
\]
For the locally continued critical values $E=(E_a)_a$ the chain
rule at a stationary point gives
\begin{equation}\label{eq:normal}
  D(\Pi_r E)_a[v]=-(m_a-\bar m)\tr L v .
\end{equation}
In particular, transversality in the full field space means affine
independence of the $r$ magnetization vectors. In the affine
family it means affine independence of $L\tr m_1,\ldots,L\tr m_r$.
Projection can destroy this independence.

\begin{proposition}[Orientation character]\label{prop:orientation}
On a transverse coexistence manifold $C$ the normal bundle is
isomorphic to the bundle of zero-sum real functions on the phase
fibres. The orientation character of $TC$ on a loop with phase
permutation $\pi$ is $\sgn\pi$.
\end{proposition}

\begin{proof}
Locally $C$ is the zero set of $\Pi_r E$. Its derivative has kernel
$TC$ and maps the normal space isomorphically onto $W_r$.
Relabelling the phases permutes the entries of this map, so the
local isomorphisms agree as bundle maps. On $W_r$ a permutation has
determinant $\sgn\pi$, since it fixes the complementary line
$\R\one$ pointwise. The ambient field family is oriented, giving
the same orientation character on the tangent bundle.
\end{proof}

This argument applies to any transverse Maxwell stratum in an
oriented parameter space, provided the minimizing branches form a
finite covering and their continued values are smooth. For the
Bethe problem, \eqref{eq:normal} makes the required rank a condition
on the restrictions $L\tr m_a$ to the allowed field directions.

For a loop exchanging just phases $i$ and $j$, the permutation
negates $e_i-e_j$ and fixes its orthogonal complement in $W_r$
pointwise. Thus the normal bundle pulled back to the loop is the sum
of a M\"obius line bundle and a trivial bundle of rank $r-2$.
The twisted coordinate measures the difference $E_i-E_j$.

For $d=r-1$ the transverse locus is discrete. For $d=r$ its
components are one-dimensional manifolds, hence orientable with
cyclic fundamental group. Their permutation images are cyclic and
even. This proves the dimension bound in Theorem~\ref{thm:obstructions}.
The rank hypothesis is needed for this argument.

\subsection{Balanced signs}

In Harary's terminology \cite{harary}, balance means that every
cycle has positive sign. Equivalently, the negative edges are the
edges across a vertex bipartition \cite[Theorem~2.1]{zaslavsky}.
Flipping the spins on one side makes $J_e>0$ on every edge.
For nonnegative fields in this gauge, Koehler
\cite[Theorem~3.4]{koehler} identifies the maximal BP fixed
point as a global optimum. We allow arbitrary fields and compare
every pair of global optima. The sign of the mixed derivatives
used below also follows from \cite[Theorem~7]{wj13}.

Work throughout in the positive coupling gauge.
By \eqref{eq:hess} all off-diagonal partial derivatives of
$\nabla F_{J,h}$ are nonpositive and they are strictly negative
across edges. For two global minima $m,n$, let $p=m\wedge n$ be
their coordinatewise minimum. Write $m=p+x$, $n=p+y$, where
$x,y\ge0$ have disjoint supports. Integration of
$x\tr\nabla^2 F_{J,h}(p+sx+ty)y\le0$ over the unit square gives
\[
 F_{J,h}(p)+F_{J,h}(m\vee n)\le F_{J,h}(m)+F_{J,h}(n).
\]
Both $p$ and $m\vee n$ must therefore be global minima.

If ordered stationary points $p\le m$ agree at a vertex $i$,
integrate the $i$th row of the Hessian on the segment from $p$
to $m$. The gradient difference is zero, the diagonal contribution
vanishes, and a strict increase at a neighbour would give a negative
sum. Equality propagates along every edge. On a connected graph this
forces $p=m$. Since $p$ agrees with at least one of $m,n$ at any
chosen vertex, $m,n$ are comparable and, if distinct, strictly
ordered at every vertex. This argument allows degenerate global
minima. On a phase covering the order at any one vertex, in the
fixed spin gauge, gives continuous global labels.

\subsection{A single magnetization on graphs of low cycle rank}

For a graph with one cycle, convexity of the constrained Bethe
free energy is known \cite[Corollary~2]{heskes04}. Weller and Jebara
\cite[Lemma~11 and supplementary Theorem~13]{wj14} give convexity
after fixing singleton marginals outside an induced subgraph with
at most one cycle. Here we fix an interior mean $m_v$, leaving both
spin values possible at $v$. A sum of squares gives strict positivity
of the restricted Hessian even with one cycle per remaining
component, including cycles of two parallel edges.

\begin{lemma}\label{lem:pseudoforest}
If $G-v$ is a pseudoforest, then $m_v$ separates all positive BP
fixed points, for arbitrary finite real couplings and fields.
\end{lemma}
\begin{proof}
Keep $m_v$ fixed. The principal block of \eqref{eq:hess} on
$G-v$ is the matrix for the induced graph at those means plus
nonnegative diagonal terms from the edges to $v$. The induced
matrix is positive definite. To see this, orient each tree away
from a root. In a unicyclic component orient the cycle cyclically
and all attached trees away from it. This works also for a cycle
of length two. The induced quadratic form is
\[
  \sum_{\text{tree roots }i}x_i^2+
  \sum_{i\to j}\frac{(x_j-\beta_{ij}x_i)^2}{1-\beta_{ij}^2}.
\]
Indeed every nonroot has one entering edge. A zero of this form
vanishes at the roots and on every cycle, since the product of the
correlations around a cycle has modulus less than one. It vanishes
everywhere by propagation. The restricted potential is strictly
convex on the open cube, hence has at most one stationary point
there. Lemma~\ref{lem:reduction} finishes the proof.
\end{proof}

For completeness, suppose $\nu(G)=|E|-|V|+1\le3$. Give each block
in the block-cut tree weight $\nu(B)$ and each cut vertex weight zero.
Bridges have weight zero, cyclic blocks of weight one are cycles,
and the weights sum to $\nu(G)$ by addition at cut vertices.
For a cyclic block $B$ and $v\in B$, the graph $B-v$ is connected
and has rank $\nu(B)-d_B(v)+1$.

If one block has weight three, delete a vertex of degree at least
three in it. The same choice works for a single block of weight
two with no further cyclic block. If there are blocks of weights
two and one, delete the first cut vertex on the path from the
former to the latter. This separates the two and reduces the rank
of the former to at most one.

It remains to consider at most three cycles in distinct blocks.
For two, a cut vertex between them suffices. For three, take the
median of their nodes in the block-cut tree. If the median is a cut
vertex, delete it. Otherwise the median is one of the three cycles,
as a bridge node has degree at most two. Delete the cut vertex on
that cycle leading towards one of the other two. This breaks the
middle cycle and separates the outer two. With at most one cycle
any vertex works. In all cases Lemma~\ref{lem:pseudoforest} gives
a global ordering by $m_v$, completing Theorem~\ref{thm:obstructions}.

\section{Prescribing a potential with critical four-vertex blocks}
\label{sec:blocks}

We first allow the couplings to move in a fixed sign chamber.
The graph in this section is an intermediate multigraph. Each edge
will later acquire its own subdivision vertex.

\subsection{Two choices of the limiting potential}

The construction works with two parameter choices in
\eqref{eq:prototype}. Set $v_a=\one-2e_a$, where $e_a$ denotes a
coordinate vector in $\R^r$.

\begin{lemma}\label{lem:wells}
For $r\ge3$ and all sufficiently small $\eps>0$, $V_\eps$ has
$3^r$ real critical points, all nondegenerate, with index polynomial
$(2+q)^r$. For $r=3$ and $\eps=1$ the index polynomial is
$3+3q+q^2$, again with no degeneracy. In either case the $v_a$ are
exactly the global minima, with common value zero.
\end{lemma}
\begin{proof}
The two sums of squares vanish simultaneously exactly at the $v_a$.
Let $S=\sum X_j$. At a critical point
\[
 X_j^3-X_j+\eps(S-r+2)=0,\qquad
 \sum X_j^4+\eps\left(S-\frac{r-2}2\right)^2
 =|X|^2+\frac{\eps(r-2)^2}{4}.
\]
The second equation bounds all real critical points uniformly for
$0\le\eps\le1$. At $\eps=0$ each coordinate is $0$ or $\pm1$,
with second derivative $-1$ or $2$, respectively. Each point
persists with its index, and compactness excludes extra points
as $\eps\downarrow0$.

For $r=3$, $\eps=1$, the coordinates are roots of
$x^3-x+S-1=0$. If all three are distinct, their sum is zero, but
$x^3-x-1$ has only one real root. If all coincide, the common
value $\tau$ satisfies $\tau^3+2\tau-1=0$ and lies in $(0,1/2)$.
In the remaining case write the triple as $(u,u,v)$ up to order.
Subtraction gives $u^2+uv+v^2=1$. Thus
$S^2+3v^2=4$, $S^2-1=3u(u+v)$, and the equation for $u$ reads
\[
 0=-uv(u+v)+S-1=(S-1)\bigl(1-(S+1)v/3\bigr).
\]
Since $Sv\le 2/\sqrt3$ and $v\le 2/\sqrt3$, we get $S=1$,
then $u=0$ or $1$. The Hessian is
$\diag(3X_j^2-1)+\one\one\tr$, giving the following complete list.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Representative & Multiplicity & Hessian eigenvalues & Index\\
\midrule
$(-1,1,1)$ & 3 & $2,2,5$ & 0\\
$(1,0,0)$ & 3 & $-1,2-\sqrt3,2+\sqrt3$ & 1\\
$(\tau,\tau,\tau)$ & 1 & $3\tau^2-1,3\tau^2-1,3\tau^2+2$ & 2\\
\bottomrule
\end{tabular}
\end{center}
For the middle row the antisymmetric direction in the last two
coordinates has eigenvalue $-1$. On its orthogonal complement
the trace is four and the determinant is one. In the other rows
the diagonal part is scalar, so the rank-one term adds three to
the eigenvalue along $\one$.
\end{proof}

Fix $r$ and then fix one of these choices of $\eps$. Denote the
potential by $V$. There is a positive gap $g$ from zero to the
smallest value at any other critical point. In particular,
we will not need a gap uniform in $\eps$ or $r$. Up to its constant
term the potential is
\begin{equation}\label{eq:target}
 V(X)-V(0)=\frac14\sum_j X_j^4+\frac12 X\tr B X-\eta\one\tr X,
 \qquad B=-I+\eps\one\one\tr,\qquad \eta=\eps(r-2).
\end{equation}

\subsection{A matrix of independently adjustable second derivatives}

Use $M$ copies of $K_4$, with $M=r+1$ or $r+3$. In copy $k$ give
all six edges the common weight $t_k=\tanh J_k$. We want to
vary an off-diagonal entry of the reduced Hessian through zero
while keeping every edge sign fixed. To do this, for each
unordered pair $k,l$ join one vertex of copy $k$ to one of copy
$l$ with two distinct factors of weights
\begin{equation}\label{eq:pair}
 \tanh J_{kl,+}=c+s_{kl},\qquad \tanh J_{kl,-}=-c+s_{kl}.
\end{equation}
At zero magnetization their off-diagonal contributions cancel
when $s_{kl}=0$. Changing $s_{kl}$ in either direction breaks
the cancellation with both signs intact for $|s_{kl}|<c$.
Distribute the $M-1$ other copies among the four vertices as evenly
as possible in each block. The two factors for the same pair always
use the same endpoints. Combining them into a single edge would
change the Bethe problem.

Let $f_k$ be $1/2$ at the four vertices of copy $k$ and zero elsewhere.
They form an orthonormal family. Write
\[
 m=\sum_{k=1}^M \xi_k f_k+w,\qquad w\perp f_k\quad(1\le k\le M).
\]
Apply field $H_k/2$ at each vertex of copy $k$. The field term is
exactly $-H\tr\xi$, so the stationarity equations for $w$ do not
involve $H$.

\begin{lemma}[Control of the quadratic form]\label{lem:matrix}
For all sufficiently small real $c$ and symmetric $M\times M$
matrices $A$ near zero, one can choose $t_k,s_{kl}$ analytically in
$(c,A)$ so that after solving the $w$ equations near zero, the
reduced potential, normalized to vanish at zero, is
\begin{equation}\label{eq:center}
 W(\xi)=\tfrac12\xi\tr A\xi-H\tr\xi+Q_{c,A}(\xi)+R_{c,A}(\xi).
\end{equation}
Here $Q_{c,A}$ is a homogeneous quartic satisfying
\[
 Q_{c,A}(\xi)=\gamma\sum_k\xi_k^4+O((|c|+\|A\|)|\xi|^4),
 \qquad \gamma=\tfrac1{216}.
\]
The analytic remainder and its derivatives of orders $j\le3$ are
$O(|\xi|^{6-j})$, uniformly near the origin. The eliminated Hessian
is positive definite, and
\begin{equation}\label{eq:west}
 |w|\le C\bigl((|c|+\|A\|)|\xi|+|\xi|^3\bigr),\quad
 t_k=\tfrac12+O(c^2+\|A\|),\quad s_{kl}=O(\|A\|).
\end{equation}
For $c>0$ small and $\|A\|$ sufficiently small relative to $c$,
all signs are fixed and nonzero.
\end{lemma}

\begin{proof}
Start at $c=s_{kl}=0$, $t_k=1/2$, $m=0$.
For a single block of weight $t$ the constant eigenvalue of
\eqref{eq:hess} is $(1-2t)/(1+t)$. At $t=1/2$ the other three
eigenvalues are $8/3$. The analytic implicit function theorem
eliminates $w$ uniquely in a neighbourhood. At zero field the
resulting function is even under $\xi\mapsto-\xi$, and $w$ is odd
with vanishing linear part at the starting parameters.

The reduced Hessian at zero is a Schur complement. At the starting
parameters its derivative is the derivative of the constant-mode
block itself, because the mixed block vanishes. Varying $t_k$
changes only the $kk$ entry, with derivative $-4/3$. Varying
$s_{kl}$ changes only the symmetric $kl$ entries, with derivative
$-2(1/2)^2=-1/2$ by \eqref{eq:hess}. This is an isomorphism onto
the symmetric matrices. Applying the inverse function theorem with
$c$ as a parameter realizes the matrix $A$ exactly.

For $s_{kl}=0$ the two off-diagonal contributions of a pair cancel
at zero magnetization, and each endpoint acquires the diagonal
increment $2c^2/(1-c^2)$. Each block has one simple eigenvalue near
zero. Its derivative in $t_k$ stays nonzero, so we can set it to
zero independently by $t_k=1/2+O(c^2)$. The full Hessian then has
nullity $M$ and its Schur complement vanishes.
Uniqueness of the local inverse gives $s_{kl}(c,0)=0$, yielding
the uniform parameter bounds in \eqref{eq:west}. Oddness and
analyticity now give the bound on $w$.

It remains to compute the quartic at the starting parameters.
By symmetry $w=0$ on a constant block with magnetization $\xi/2$.
Let $a=\atanh(\xi/2)$ and let $x$ be the common endpoint multiplier.
Then
\[
 a=x+\atanh(\tfrac12\tanh x)
   =\tfrac32x-\tfrac18x^3+O(x^5),\qquad
 x=\tfrac23a+\tfrac{2}{81}a^3+O(a^5).
\]
The derivative in the unit constant direction is $2(3x-2a)$
by \eqref{eq:fieldmap}, hence $\xi^3/54+O(\xi^5)$.
Zero-weight edges contribute nothing to the reduced interaction.
Integration and analyticity prove \eqref{eq:center} and the
derivative estimates.
\end{proof}

\begin{lemma}[Localization]\label{lem:local}
For all sufficiently small $c>0$, the model of
Lemma~\ref{lem:matrix} at $A=0$, $H=0$ has only the zero
stationary magnetization. For these $c$, all positive fixed
points belong to the reduction neighbourhood for sufficiently
small $A,H$.
\end{lemma}
\begin{proof}
At $c=A=H=0$ all messages on joining edges are zero.
If $\Lambda>0$ were the largest absolute internal message, then
$\Lambda\le\atanh(\tfrac12\tanh(2\Lambda))<\Lambda$, since
$\tfrac12\tanh(2\Lambda)=\tanh \Lambda/(1+\tanh^2 \Lambda)$.
Thus the origin is the only fixed point. By the compactness
following Lemma~\ref{lem:reduction}, all stationary magnetizations
tend to zero as $(c,A,H)\to0$. At $A=H=0$, the quartic is uniformly
positive on the unit sphere for small $c$. Consequently
$\xi\tr\nabla W=4Q_{c,0}(\xi)+O(|\xi|^6)>0$ near but away from
zero. This excludes any second stationary point there. Compactness
also proves the assertion with $c$ fixed.
\end{proof}

\subsection{A uniform reduction on moving subspaces}

Let $P$ have $r$ orthonormal columns in $\R^M$ and let $D$ be a
positive diagonal $r\times r$ matrix. For now assume only that
$D,D^{-1}$ are uniformly bounded and on each fixed ball
\begin{equation}\label{eq:frame}
 \left\|\gamma\sum_k (PD^{-1}X)_k^4-\tfrac14\sum_j X_j^4
 \right\|_{C^2}\le C\rho^2 .
\end{equation}
The parameter $\rho\ge0$ will be zero in the permutation construction.
The norm includes all $X$ derivatives through order two. Our choices
below obey these bounds uniformly over compact families, including
the deformations in Section~\ref{sec:collisions}.

Let $0<\delta\ll c$, $\mu=\delta^{3/2}$ and $P^\perp=I-PP\tr$,
the orthogonal projection onto the complement. The scale $\mu$
balances the quadratic and quartic terms on the frame at
$|\xi|\asymp\sqrt\mu$. Giving the complement the larger stiffness
$\delta$ makes its elimination cost only $O(\mu/\delta)=O(\sqrt\delta)$
in the rescaled potential. Prescribe
\begin{equation}\label{eq:controls}
 A=\delta P^\perp+\mu PDBDP\tr,\qquad
 H=\mu^{3/2}PD(\eta\one+u),\qquad u\in W_r .
\end{equation}
The term in $u$ will adjust the values of the $r$ minima. It is
important that changing $u$ leaves $A$ untouched.

\begin{lemma}[Scaled potential]\label{lem:scale}
For $u$ in a fixed small ball, all positive fixed points satisfy
$|\xi|\le C\sqrt\mu$. In the variables
\[
 \xi=\sqrt\mu(PD^{-1}X+Y),\qquad P\tr Y=0,
\]
one can eliminate $Y$ in a positive definite direction on a fixed
$X$ ball containing all these points. The critical point problem
on this ball is that of a function
\begin{equation}\label{eq:error}
 \Phi_u(X)=\Phi_0(X)-u\tr X,\qquad
 \|\Phi_0-V\|_{C^2}\le C(c+\rho^2+\sqrt\delta).
\end{equation}
Values of $\Phi_u$ are Bethe values divided by $\mu^2$, up to a
common additive constant. All eliminated directions preserve index
and nullity. The constants depend only on $M$, the fixed target and the
uniform bounds on the frames and scales.
\end{lemma}

\begin{proof}
After localization, the radial derivative at a stationary point
in \eqref{eq:center} yields, for some $b>0$,
\[
 b|\xi|^4+\delta|P^\perp\xi|^2
 \le C\mu|\xi|^2+C\mu^{3/2}|\xi|.
\]
Here the uniform positive lower bound for $Q_{c,A}$ absorbs the
sixth-order remainder. Division by $\mu^2$ gives the claimed bound
on $|\xi|/\sqrt\mu$. It also bounds $X=DP\tr\xi/\sqrt\mu$ and
$Y=P^\perp\xi/\sqrt\mu$. Enlarge the balls to contain these bounds
and all critical points of $V$ in their interiors.

Write $P_D=PD^{-1}$. Substituting into $W/\mu^2$ gives
\begin{align}
 \tfrac12 X\tr B X-(\eta\one+u)\tr X
 +\frac{\delta}{2\mu}|Y|^2+G(X,Y),\qquad
 G(X,Y)=Q_{c,A}(P_D X+Y)+O_{C^3}(\mu).
 \label{eq:normalform}
\end{align}
The estimate follows by differentiating the analytic remainder on
the fixed balls. On the complement of $P$ the stationarity equation
is $Y=-(\mu/\delta)\nabla_YG(X,Y)$. Its right side maps the
$Y$ ball into itself with Lipschitz constant below $1/2$ for small
$\delta$. Thus the solution is unique there, and
$\|Y(\cdot)\|_{C^2}=O(\mu/\delta)$ by twice differentiating the
equation. Indeed the inverse of $I+(\mu/\delta)G_{YY}$ has norm
at most two and the third derivatives of $G$ are bounded. This
also gives a positive definite eliminated Hessian.
All estimates are in orthonormal coordinates on the complement,
independent of any choice of basis.

Substitution costs $O_{C^2}(\mu/\delta)$ relative to setting $Y=0$,
including the large quadratic term in \eqref{eq:normalform}.
The quartic coefficient error is $O_{C^2}(c+\delta)$, and
\eqref{eq:frame} costs $O_{C^2}(\rho^2)$. Add $V(0)$ to normalize
and use $\mu/\delta=\sqrt\delta$. The field correction acts
exactly as $-u\tr X$ because neither eliminated equation depends on
$u$. This proves \eqref{eq:error}.
\end{proof}

\section{Keeping the minima tied while exchanging them}
\label{sec:loops}

\subsection{The value correction}

Let $(P,D)$ range over a compact family satisfying
\eqref{eq:frame} with uniform bounds on $D,D^{-1}$.
Use the same $c,\delta$ throughout the family and
write $\zeta=c+\rho^2+\sqrt\delta$.

\begin{lemma}[Exact coexistence]\label{lem:correction}
For $\zeta$ sufficiently small there is a unique small $u\in W_r$
for which the $r$ critical points near $v_1,\ldots,v_r$ in scaled
coordinates have equal Bethe value. The correction is
$O(\zeta)$ and depends analytically on local frame parameters.
These $r$ points give all the global minima. Their value differences
have rank $r-1$ with respect to the fields. All positive fixed
points have the same counts by index as in Lemma~\ref{lem:wells}.
\end{lemma}

\begin{proof}
On the ball of Lemma~\ref{lem:scale}, take small disjoint balls
about all critical points of $V$. Every sufficiently small $C^2$
perturbation has precisely one critical point in each ball and
preserves its index. Indeed, for a centre $x$ use
$X\mapsto X-(\nabla^2 V(x))^{-1}\nabla\Phi_u(X)$, which is a
contraction into that ball after first making the radius small
and then the perturbation small. Outside the balls the gradient of
$V$ has a positive lower bound. Together with localization this
accounts for all positive fixed points for every sufficiently small
$u$, uniformly over the family.

Let $X_a(u)$ be the point near $v_a$, $E_a(u)=\Phi_u(X_a(u))$,
and $K(u)=\Pi_r E(u)\in W_r$. We have
\[
 X_a(u)=v_a+O(\zeta+|u|),\qquad
 DE_a(u)[d]=-X_a(u)\tr d .
\]
For $d\in W_r$ we have $-v_a\tr d=2d_a$, so
\[
  K(0)=O(\zeta),\qquad DK(u)=2I_{W_r}+O(\zeta+|u|).
\]
On a sufficiently small fixed ball in $W_r$, $u\mapsto u-K(u)/2$
is a contraction with constant at most $1/2$. Its displacement at
zero is $O(\zeta)$, so for small enough $\zeta$ it maps the ball
into itself. Its unique fixed point has size $O(\zeta)$ and is
analytic by the implicit function theorem. One may use local
orthonormal bases for the complement of $P$ in this argument.
Uniqueness of the eliminated vector $Y$ and the correction $u$
makes the local solutions agree on overlaps.

Each scaled critical value now differs from its model value by
$O(\zeta)$. Choose this smaller than $g/3$ with $g$ as in
Section~\ref{sec:blocks}. The selected minima are tied below every
other stationary point. The boundary argument in
Lemma~\ref{lem:reduction} excludes further global minima.
Finally, $DK$ is invertible on $W_r$. At fixed frame, $u$ acts
linearly through the physical vertex fields alone, and scaling
all values by $\mu^2$ preserves rank.
\end{proof}

\paragraph{Closing a path.}
Let $R$ be an $r\times r$ permutation matrix. Replacing
$(P,D)$ by $(PR,R\tr D R)$ and $u$ by $R\tr u$ leaves
\eqref{eq:controls} unchanged because $B$ commutes with $R$
and $R\one=\one$. The unique local inverse in
Lemma~\ref{lem:matrix} therefore gives identical edge weights.
The coordinate change is $X\mapsto R\tr X$ and the list of
critical values is permuted. Uniqueness in
Lemma~\ref{lem:correction} implies that the correction for the
new frame is indeed $R\tr u$. Thus all physical fields agree
exactly. If the frames at the two ends of a path are related
this way, the phase near $v_a$ at the end is the one near $R v_a$
in the initial coordinates. The disjoint balls in the proof
identify these continuations throughout the path.

\subsection{One spare coordinate}

Take $M=r+1$, index the rows by $0,\ldots,r$, and start with the
frame $U_0=(e_1,\ldots,e_r)$, leaving row zero unused. To interchange
columns $i,i+1$, move column $i$ to row zero, column $i+1$ to
row $i$, then column $i$ to row $i+1$. In each move from row $p$
to a vacant row $q$ the column varies as
\[
  \cos\theta\,e_p+\sin\theta\,e_q,\qquad 0\le\theta\le\pi/2 .
\]
Use equal time intervals for the three moves. At every time the
columns of $U$ have disjoint supports, norm one and nonnegative
entries. If $R_i$ interchanges $i,i+1$, the endpoint is $U_0 R_i$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x/\label in {0/0,1.75/{1/3},3.5/{2/3},5.25/1}{
  \node[ink] at (\x,2.86) {$\label$};
  \foreach \y in {0,1,2} {\draw[ink!45] (\x,\y) circle (0.23);}
}
\node[ink,anchor=east] at (-.42,2.86) {$t$};
\node[anchor=east] at (-.42,2) {row $0$};
\node[anchor=east] at (-.42,1) {row $i$};
\node[anchor=east] at (-.42,0) {row $i+1$};
\draw[sea,very thick,->] (.26,1.15) -- (1.48,1.84);
\draw[clay,very thick,->] (2.01,.15) -- (3.23,.84);
\draw[sea,very thick,->] (3.71,1.77) -- (5.03,.25);
\foreach \x/\y in {0/1,1.75/2,3.5/2,5.25/0}
  \fill[sea] (\x,\y) circle (.23) node[white] {$a$};
\foreach \x/\y in {0/0,1.75/0,3.5/1,5.25/1}
  \fill[clay] (\x,\y) circle (.23) node[white] {$b$};
\draw[ink!25] (6.3,-.3)--(6.3,3);
\begin{scope}[shift={(9.2,1.1)},scale=1.2]
\node[ink] at (0,1.47) {Target observations};
\draw[ink!45] (-1,0)--(1,0);
\draw[sea,very thick,->] (-1,0) arc (180:342:1);
\draw[clay,very thick,->] (1,0) arc (0:162:1);
\fill[sea] (-1,0) circle (.066) node[left] {$i$};
\fill[clay] (1,0) circle (.066) node[right] {$i+1$};
\fill[ink] (0,0) circle (.032) node[above] {$i+\tfrac12$};
\end{scope}
\end{tikzpicture}
\caption{One adjacent exchange. Left, the moving columns $a=i$ and
$b=i+1$ at the endpoints of three successive quarter turns. The empty circle
marks the unused row. Right, the simultaneous motion prescribed in
the observation plane. The points start at $i$ and $i+1$ and turn
counterclockwise about $i+\tfrac12$ as in \eqref{eq:half}.
The left panel alone suffices for Theorem~\ref{thm:permutation}.}
\label{fig:exchange}
\end{figure}

Set $P=U$ and
\begin{equation}\label{eq:D}
 D_{jj}=\left(4\gamma\sum_k U_{kj}^4\right)^{1/4}.
\end{equation}
The sum lies in $[1/2,1]$. Disjointness gives
\eqref{eq:frame} with zero error. At the endpoint
$D=R_i\tr D(0)R_i$. We have constructed $r-1$ closed physical
paths with the same starting parameters and phase permutations
$(i,i+1)$. They generate $S_r$. For the seven-point choice in
Lemma~\ref{lem:wells} the same coordinate change permutes the three saddles near the coordinate vectors
and fixes the point near $(\tau,\tau,\tau)$.

\subsection{Two extra rows for observing a braid}\label{sec:observe}

Take $M=r+3$ and either choice of potential in Lemma~\ref{lem:wells}.
We identify $\R^2$ with the complex plane.
The target configuration starts at $z_j(0)=j$. During the frame
exchange above let $p_i=i+1/2$ and prescribe
\begin{equation}\label{eq:half}
 z_i(t)=p_i-\tfrac12 e^{\pi\ii t},\qquad
 z_{i+1}(t)=p_i+\tfrac12 e^{\pi\ii t},\qquad
 z_j(t)=j\quad(j\ne i,i+1).
\end{equation}
The minimum distance is one and the sum of the points is constant.
Write $Z$ for the real $2\times r$ matrix with columns
$(\Re z_j,\Im z_j)\tr$,
and keep $U,D$ from the preceding construction. For $\rho>0$
small define
\begin{equation}\label{eq:visible}
 \Omega=\rho ZD,\qquad S=(I-\Omega\tr \Omega)^{1/2},\qquad
 P=\begin{pmatrix}\Omega\\US\end{pmatrix}.
\end{equation}
The positive definite square root exists since $\|\Omega\|<1/2$ for
small $\rho$, and $P\tr P=I$. At the endpoint $Z(1)=Z(0)R_i$,
so $S(1)=R_i\tr S(0)R_i$ and $P(1)=P(0)R_i$ exactly.
As $S=I+O(\rho^2)$, the last $r+1$ rows perturb the quartic
in \eqref{eq:frame} by $O_{C^2}(\rho^2)$ on a fixed ball.
The first two rows contribute only $O_{C^2}(\rho^4)$.
Thus all estimates and the closing argument still hold.

Choose one fixed vertex in each of the first two blocks. Their
magnetizations on the corrected branch with label $a$ give
\begin{equation}\label{eq:separation}
 \obs_a(t)=
 \frac{\rho\sqrt\mu}{2}\left(\sum_j z_j(t)-2z_a(t)\right)+e_a(t),
 \qquad |e_a(t)|\le C\sqrt\mu(c+\rho^2+\sqrt\delta).
\end{equation}
Indeed the first two rows of $PD^{-1}$ are $\rho Z$, and
$X_a=v_a+O(\zeta)$ after the correction. Each vertex magnetization
is $\xi_k/2$ plus an entry of $w$. The estimates on $w$ from
\eqref{eq:west} and on $Y$ from Lemma~\ref{lem:scale} give the
remaining errors in \eqref{eq:separation}. This is an estimate for
two individual vertices, without averaging over copies.

The leading terms have mutual distances at least $\rho\sqrt\mu$.
The constant $C$ can be fixed for all small parameters since $r$,
$\eps$ and the finite list of paths have been fixed. First choose
$\rho$ small, then $c$ small, then $\delta$ small enough relative
to $c$ that the previous lemmas hold and
\[
  C(\rho^2+c+\sqrt\delta)<\rho/4 .
\]
During straight interpolation from the leading terms to the
actual observations, the distance of each pair stays above
$\rho\sqrt\mu/2$. Both endpoint lists at $t=1$ are obtained
from those at $t=0$ by $R_i$, so the interpolated configurations
form a loop at every stage of the homotopy.
The leading configuration is the image of the targets under a
fixed orientation-preserving similarity with multiplier $-\rho\sqrt\mu$.
All starting configurations and the paths identifying their
base points are common to the $r-1$ exchanges. Thus, with one
base point identification, the resulting braids are the standard
positive half twists $\sigma_i$.

By the Artin presentation and its configuration space
interpretation \cite[Theorem~1.12 and Section~1.4]{kt}, these
adjacent half twists generate $B_r$. Here we take a counterclockwise
half turn as the positive generator.

\paragraph{Three phases with only seven positive fixed points.}
Set $r=3$, $\eps=1$ and $M=6$. The three wells are still
$v_a=\one-2e_a$. Lemma~\ref{lem:wells} gives a positive gap
to the values at the other four critical points and invertible
Hessians at all seven points. Consequently the localization and
contraction arguments give exactly seven positive fixed points
with indices $0,0,0,1,1,1,2$. The three corrected wells exhaust
the local minima.
The leading derivative $2I_{W_3}$ of the value correction uses only
the $v_a$, as does the leading term in \eqref{eq:separation}.
The same choice of small parameters in the order $\rho,c,\delta$
therefore realizes $\sigma_1,\sigma_2$ for this fixed potential.
No step in the construction of the two observations requires
$\eps$ to approach zero.

\subsection{Fixed couplings by subdivision}\label{sec:subdivide}

The construction so far changes both couplings and fields. We convert the whole family to a
fixed coupling vector while keeping the observed spins. The local
identity is a decoration--iteration transformation
\cite[Section~2.1, equation~(3)]{strecka}. For the present purpose
we must also compare stationary points, their indices and the
linearized dynamics on the two graphs.

\begin{lemma}\label{lem:subdivide}
Suppose the signs are fixed and
$0<|J_e|<\tfrac12\log\cosh 2$ on every edge. Subdivide each edge
once with its own new vertex. There are fixed half-edge couplings
in $\{-1,1\}$ and a single-valued analytic choice of fields on the
subdivision which preserve all positive fixed points bijectively,
their old magnetizations, index, nullity, Bethe value differences
and linear attraction.
\end{lemma}

\begin{proof}
For an edge $ij$ of sign $s$ with new vertex $w$, take
$J_{iw}=1$, $J_{wj}=s$. Give $w$ field $a>0$. Summing out its
spin gives
\begin{equation}\label{eq:series}
 2\cosh(a+x+sy)
   =\exp\{k(a)+\chi(a)x+s \chi(a)y+s j(a)xy\},
 \qquad x,y\in\{-1,1\},
\end{equation}
where $k$ is independent of $x,y$ and
\[
 \chi(a)=\tfrac14\log\frac{\cosh(a+2)}{\cosh(a-2)},\qquad
 j(a)=\tfrac14\log\frac{\cosh(2a)+\cosh 4}{\cosh(2a)+1}.
\]
The last function is an analytic diffeomorphism from $(0,\infty)$
onto $(0,\tfrac12\log\cosh2)$ with negative derivative. Choose
$j(a)=|J_e|$ and subtract the endpoint shifts $\chi_{e,i}=\chi(a)$ and
$\chi_{e,j}=s\chi(a)$ from the old fields, summing over all incident
edges.

In the subdivided reduced potential let $n$ be the new means.
At fixed old means the $n$ Hessian is diagonal positive definite
by \eqref{eq:hess}. Each partial derivative runs from $-\infty$ to
$+\infty$ by \eqref{eq:fieldmap} and the bounded messages. There is
a unique analytic minimizing $n$. Eliminating it gives the original
reduced potential up to a constant. To verify this last statement,
the contribution of the two edges and the entropy correction at $w$
uses the entropy
\[
 \Ent(b_{iw})+\Ent(b_{wj})-\Ent(b_w).
\]
It is the maximum joint entropy on the three spins with these two
tables, attained by conditional independence given the middle spin.
Minimizing the path contribution with fixed endpoint means thus
amounts to minimizing energy minus entropy over all three-spin laws
with these means. First optimize the conditional law of the middle
spin given both endpoints. Its contribution is the negative logarithm
of \eqref{eq:series}. The shifts cancel against the corrected fields
and the original edge term remains up to $-k(a)$. Taking the Schur complement of the positive $n$ block proves
the index and nullity claims.

For the dynamics write the subdivided update in the two directions
as $\widehat T(x,y)=(A_0(y),D_0(x))$. Here $x$ denotes messages
arriving at the new subdivision vertices and $y$ those arriving at
the old vertices. Write $U_{i\to j}=\chi_{e,j}$.
Summing first over the sending spin and then over the middle spin,
or in reverse order using \eqref{eq:series}, gives
\begin{equation}\label{eq:two}
  D_0(A_0(U+z))=U+T(z).
\end{equation}
For example, in the forward direction the two updates send
a cavity field $X$ to
\[
 g_s(a+g_1(X))=s \chi(a)+g_{s j(a)}(X+\chi(a)).
\]
Indeed, for $e=ij$ put $X_0=h_i+\sum_{f\ni i,\,f\ne e}z_{f\to i}$.
With $y=U+z$ the field sent into the first half-edge is
\[
 X=h_i-\sum_{f\ni i}\chi_{f,i}
   +\sum_{f\ni i,\,f\ne e}(\chi_{f,i}+z_{f\to i})
   =X_0-\chi_{e,i}.
\]
Thus $X+\chi(a)=X_0$ and the output shift $s\chi(a)$ is precisely
$U_{i\to j}$. Reversing the endpoints interchanges the two shifts. This identity holds for all real $z$.
The fixed points correspond by $y=U+z$, $x=A_0(y)$.
The square of the derivative has blocks $A_0'D_0'$ and $D_0'A_0'$,
the latter equal to $DT$. Their nonzero spectra agree, so
$\rho_{\rm sp}(D\widehat T)^2=\rho_{\rm sp}(DT)$, where
$\rho_{\rm sp}$ is spectral radius.
\end{proof}

Since $\atanh(1/2)=\tfrac12\log 3<\tfrac12\log\cosh 2$
($\cosh 2>1+2^2/2$), the lemma applies to
the internal edges by \eqref{eq:west}, and to the joining edges
by \eqref{eq:pair}. The corrections of the old fields in the lemma
depend only on the old couplings. Variations of $u\in W_r$ in
\eqref{eq:controls} therefore still give rank $r-1$ in
\eqref{eq:normal}. All loops remain based at the same physical
field for each construction.

The intermediate graph has $4M$ vertices and
$6M+2\binom M2=M(M+5)$ edges. Each old vertex has three internal
edges and at most $\lceil(M-1)/4\rceil$ pairs of joining edges.
Subdivision preserves the old degrees and gives each new vertex
degree two. The resulting graph is connected, simple and bipartite
with
\[
 |V|=M(M+9),\qquad |E|=2M(M+5),\qquad
 \Delta\le3+2\lceil(M-1)/4\rceil .
\]
For the seven-point examples, $M=4$ gives 52 vertices and 72 edges
for the permutation construction, while $M=6$ gives 90 vertices
and 132 edges for the braid construction.

\section{Attraction, tracking and the topology of the phase covering}
\label{sec:dynamics}

\subsection{A stability test near the decoupled blocks}

We check the full message dynamics, including perturbations which
break all within-block symmetries. The argument applies with any
fixed number $M$ of blocks and does not use the dimension of the
complement of the moving frame.

\begin{lemma}[Multipliers near the critical blocks]\label{lem:pencil}
In a neighbourhood of the decoupled zero-field critical blocks of
Lemma~\ref{lem:matrix}, a nondegenerate stationary point near the
origin of index $k$ has exactly $k$ synchronous BP multipliers
outside the closed unit disk, counted with multiplicity. They are
real and greater than one. Every other multiplier has modulus less
than one.
\end{lemma}

\begin{proof}
At a stationary point define the symmetric matrix
\begin{equation}\label{eq:pencil}
 \mathcal H(s)=I+\sum_{e=ij}
 \frac{1}{1-s^2\beta_e^2}
 \begin{pmatrix}s^2\beta_e^2&-s\beta_e\\-s\beta_e&s^2\beta_e^2
 \end{pmatrix}_{ij}.
\end{equation}
At $s=1$ this is the normalized Hessian in \eqref{eq:hess}.
The weighted Ihara--Bass determinant identity for the
nonbacktracking operator \cite{wf} takes the form
\begin{equation}\label{eq:bass}
 \det(I-sDT)=\prod_e(1-s^2\beta_e^2)\det\mathcal H(s).
\end{equation}
In particular, at $s=1$ we obtain
\[
 \det(I-DT)=
 \prod_e(1-\beta_e^2)\prod_i(1-m_i^2)\det\nabla^2 F_{J,h}(m).
\]
All prefactors are positive. By Lemma~\ref{lem:reduction}, this
proves the equivalence of the two nondegeneracy conditions in the
introduction. Attraction further requires every multiplier to
have modulus less than one.

We give the derivation for the present conventions. On the
optimizing pair $ij$, differentiation in $x_{i,e}$ at fixed
$x_{j,e}$ gives
$g_{J_e}'(x_{i,e})=\operatorname{Cov}(s_i,s_j)/D_j
=\beta_e\sqrt{D_i/D_j}$. Scaling each message perturbation
arriving at $j$ by $\sqrt{D_j}$ thus conjugates $DT$ to $AN-R$,
where
\[
 (Ax)_{i\to j}=\beta_e x_i,\qquad
 (Ny)_i=\sum_{e\ni i} y_{e\to i},\qquad
 (Ry)_{i\to j}=\beta_e y_{j\to i}.
\]
The reverse arc in $R$ has the same edge label. Thus
$I-sDT$ is similar to $I+sR-sAN$. Factoring out $I+sR$ and using
$\det(I-XY)=\det(I-YX)$ gives
\[
 \det(I-sDT)=\det(I+sR)\det\bigl(I-sN(I+sR)^{-1}A\bigr).
\]
On the two arcs of $e$ the first factor contributes $1-s^2\beta_e^2$.
Inverting the same two-by-two block in the second factor gives
$\mathcal H(s)$ inside the determinant, proving \eqref{eq:bass}
where the inverses exist and hence as a rational identity.

At the decoupled point write $b=s/2$. Each block of
$\mathcal H(s)$ has eigenvalue $(1-2b)/(1+b)$ on the constant
direction and $(1+b+2b^2)/(1-b^2)$ on its orthogonal complement.
The six edges and four eigenvalues in \eqref{eq:bass} give
\[
 (1-b^2)^6\frac{1-2b}{1+b}
 \left(\frac{1+b+2b^2}{1-b^2}\right)^3
 =(1-b^2)^2(1-b)(1-2b)(1+b+2b^2)^3.
\]
The joining weights are zero at this point. Thus exactly $M$
multipliers are at $1$, and all others have modulus at most
$1/\sqrt2$.

Eliminate the within-block zero-sum directions of $\mathcal H(s)$
by a Schur complement $K(s)$ on the $M$ constant directions.
This elimination is positive definite on a small real interval
around $1$, uniformly under small perturbations. At the decoupled
point
\[
 K(s)=\frac{1-s}{1+s/2}I_M,\qquad K'(1)=-\tfrac23 I_M.
\]
Choose $a>0$ small. By continuity, throughout a neighbourhood of
the decoupled point,
\[
 K(1-a)\succ0,\quad K(1+a)\prec0,\quad
 K'(s)\preceq-\tfrac13 I_M\quad (1-a\le s\le 1+a).
\]
Each ordered eigenvalue crosses zero once, strictly downwards.
For a multiple crossing the order of the determinant zero equals
the kernel dimension. Indeed, eliminate the invertible block on the
orthogonal complement of the kernel at the crossing. The derivative
of the remaining block is the negative definite restriction of $K'$.

These $M$ crossings exhaust the multipliers near one by
\eqref{eq:bass} and continuity of the spectrum with multiplicities,
since a crossing at $s$ gives a multiplier $1/s$.
At $s=1$ the negative index of $K(1)$ is $k$ by
\eqref{eq:hess}, and its kernel is zero. Exactly $k$ crossings
have already occurred. The multipliers outside the cluster stay strictly inside the disk.
\end{proof}

\begin{proof}[Completion of Theorems \ref{thm:permutation} and \ref{thm:braid}]
Fix $M$ for the construction at hand. By
Lemmas~\ref{lem:matrix}--\ref{lem:scale}, all stationary points
on every generating path approach the decoupled point as the small
parameters decrease in the indicated order. In particular
Lemma~\ref{lem:pencil} applies simultaneously to all these points.
For the two observed spins the extra rows change $P$ but leave the
limit of the $M=r+3$ blocks unchanged. We may decrease $c$ and then
$\delta$ after fixing $\rho$, still satisfying \eqref{eq:separation}.
Every index-zero branch on the paths is attracting.
Lemma~\ref{lem:subdivide} transfers this conclusion to fixed
couplings.

In the full field space of the subdivision consider $\mathcal A_r(J)$,
the part of the transverse $r$-phase locus where all positive fixed
points are nondegenerate and every phase is attracting. These are
open conditions within the locus by compactness and local continuation.
Take the component of $\mathcal A_r(J)$ through $h_*$. This is
$C$ in Theorem~\ref{thm:permutation} and $\Call$ in the construction
of Theorem~\ref{thm:braid}. In the latter case remove the fields
with coincident observations and take the component $\Csep$ through
$h_*$ of the resulting open set. The count by index is constant on
each component by Section~\ref{sec:geometry}.

The first construction gives adjacent transpositions in $C$.
In the second, write $\ell_i$ for the field loop of the $i$th
exchange after subdivision. All $\ell_i$ lie in $\Csep$, with
$\beta([\ell_i])=\sigma_i$. This proves surjectivity for both
index polynomials, including the seven-point case with six blocks.
\end{proof}

\subsection{Following a phase by synchronous updates}

The continuation in these theorems has a dynamical meaning. Start
at one of the phases and slowly traverse a fixed loop.
No damping or inner iteration at each field is required.

\begin{proposition}\label{prop:tracking}
Let $h(s)$, $0\le s\le1$, be a piecewise $C^1$ loop with bounded
speed in $C$ or $\Call$, and let $z_*(s)$ be the messages of
one lifted phase. With $z_0=z_*(0)$, set
\[
 z_{k+1}=T_{J,h(k/N)}(z_k),\qquad 0\le k<N .
\]
Then $\max_{0\le k\le N}|z_k-z_*(k/N)|=O(N^{-1})$.
For all sufficiently large $N$, subsequent iterations at the
initial field converge to $z_*(1)$.
\end{proposition}

\begin{proof}
The lift is Lipschitz by compactness and local analytic continuation.
Write $A_s=DT_{J,h(s)}(z_*(s))$. Choose a radius strictly between
$\max_s\rho_{\rm sp}(A_s)$ and one. The resolvents on this circle
are uniformly bounded, so the Cauchy integral for matrix powers
gives a fixed integer $p$ with $\sup_s\|A_s^p\|<1/4$.
By continuity, on a ball of uniform small radius about each
$z_*(s)$, the frozen $p$-step map is $1/2$-Lipschitz.
For these $p$ steps the actual maps differ from the frozen
composition by $O(1/N)$, by telescoping with bounded first
derivatives on a common compact neighbourhood. The target also
moves by $O(1/N)$. At block endpoints the errors satisfy
$e_{j+1}\le e_j/2+C/N$. Starting at zero, they stay in the
chosen balls for large $N$ and are $O(1/N)$. The bounded derivatives
give the same order for intermediate and leftover steps.
The endpoint lies in the attracting neighbourhood of the continued
phase at the initial field. The iterates at intermediate fields
are approximations to the stationary branch.
\end{proof}

\subsection{Orientation and pure braids}

Over each of $C$, $\Csep$ and $\Call$ the phase covering is
connected, since the permutation action is transitive. There is
no continuous choice of a single phase, as such a section would
give a common fixed label. By Proposition~\ref{prop:orientation},
each of the three manifolds and its normal bundle are nonorientable.

For example, in the three-phase case the centred critical values
$(y_1,y_2,y_3)\in W_3$ are local transverse coordinates.
The region of unique optimality for phase $a$ has
$y_a<y_b$ for both $b\ne a$. Its two boundary rays give the two
possible ties with another global minimum. The three regions are
permuted on following the transverse coordinates around a loop
in the coexistence manifold. Figure~\ref{fig:fan} shows the effect on the identity
of the winning phase when the fields move slightly off coexistence.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\foreach \x/\first/\second/\title in {0/1/2/Initial,7/2/1/Continued}{
 \begin{scope}[shift={(\x,0)}]
 \fill[sea!10] (0,0)--(30:1.7) arc (30:150:1.7)--cycle;
 \fill[clay!11] (0,0)--(150:1.7) arc (150:270:1.7)--cycle;
 \fill[ink!8] (0,0)--(270:1.7) arc (270:390:1.7)--cycle;
 \foreach \a in {30,150,270} \draw[ink,thick] (0,0)--(\a:1.7);
 \draw[ink!45] (0,0) circle (1.7);
 \fill[ink] (0,0) circle (.045);
 \node[sea] at (90:1.02) {Phase $\first$};
 \node[clay] at (210:1.02) {Phase $\second$};
 \node[ink] at (330:1.02) {Phase $3$};
 \node[ink] at (0,-2.08) {\title\ labels};
 \end{scope}
}
\draw[ink,thick,->] (2.25,0)--(4.75,0)
 node[midway,above] {Loop $(12)$};
\end{tikzpicture}
\caption{The same transverse disc at the base field, before and
after continuing the phase labels along a loop in the three-phase
locus. The fields and the subdivision into sectors are unchanged.
Colours mark fixed regions of the disc. The centre has three global minima, the open radii drawn
in dark ink have two, and each open sector has one.}
\label{fig:fan}
\end{figure}

\begin{corollary}\label{cor:pure}
In Theorem~\ref{thm:braid} the covering of all orderings of the
phases over $\Csep$ is connected and its ordered observations
realize the entire pure braid group $PB_r$. For each $i$, the
class of $\ell_i$ generates a direct summand $\Z$ of
$H_1(\Csep;\Z)$. The first Stiefel--Whitney class $w_1$ records
orientation reversal by $1\in\Z/2$. For every loop $\ell$ in $\Csep$,
\[
 \langle w_1(T\Csep),[\ell]\rangle
 =\wind(\mathcal D\circ\ell)\pmod 2,\qquad
 \mathcal D=\prod_{a<b}(\obs_a-\obs_b)^2 .
\]
The least dimension of a continuous real vector observation
separating all phases at each field of $\Csep$ is two.
\end{corollary}
\begin{proof}
The permutation image of $\beta$ is $S_r$, which acts transitively
on all orderings. A preimage loop of any pure braid therefore lifts
to a closed loop of ordered phases.

The discriminant $\mathcal D$ is pulled back from the function
$\{w_a\}\mapsto\prod_{a<b}(w_a-w_b)^2$ on $\UConf_r(\C)$.
Its winding homomorphism thus factors through $\beta$.
For \eqref{eq:half}, the moving pair contributes winding one.
For every other point $k$ the joint factor of its differences
from the two moving points is
\[
 \left((p_i-k)^2-\tfrac14 e^{2\pi\ii t}\right)^2
\]
and contributes zero. The fixed similarity and common change of
base point leave the winding unchanged. Its parity therefore
agrees with the sign character on the generators $\sigma_i$ of
$B_r$, hence on every braid. Proposition~\ref{prop:orientation}
gives the formula for all field loops. The winding map on
$H_1(\Csep;\Z)$ takes each $[\ell_i]$ to one, giving a splitting.
In particular $\ell_i^2$ restores all phase labels and has winding
two.

Finally, any continuous scalar observation separating phases at
each field would give global labels by sorting, contrary to full
monodromy. The two specified magnetizations attain the bound.
\end{proof}

\subsection{How the regions of a phase diagram fit together}

The sectors in Figure~\ref{fig:fan} are disjoint in the disc.
To pass between them while keeping a unique global minimum,
follow a phase around an exchange loop and perturb the fields
slightly along the way to favour that phase. The same argument
works for any number of tied minima.

\begin{corollary}[Connected regions near coexistence]\label{cor:sectors}
Let $\mathcal C$ be any of $C$, $\Csep$ or $\Call$ in the constructions
above. Inside any open neighbourhood of $\mathcal C$ in field space there
is an open neighbourhood $U$ of $\mathcal C$ such that, for every
$1\le k\le r$, the set
\[
 U_k=\{h\in U:\text{exactly }k\text{ phases coexist at }h\}
\]
is path connected, with $U_r=\mathcal C$. For $r=3$, take a sufficiently
small transverse disc in $U$ centred at a point of $\mathcal C$.
One can pass between any two of its sectors through $U_1$ and
between any two of its open wall segments through $U_2$.
\end{corollary}

\begin{proof}
At each field of $\mathcal C$ continue the $r$ minimizing branches
as stationary points.
By the gap argument of Section~\ref{sec:geometry} they are the only
possible winners nearby. Transversality gives a product chart with
coordinates along $\mathcal C$ and transverse coordinates $y=\Pi_r E$
in a ball about zero in $W_r$. Take both factors to be balls.
We can shrink the chart so that its entire slice $y=0$ belongs to
$\mathcal C$, by openness of the additional conditions and connectedness
of the slice. Take $U$ to be the union of such charts inside the
prescribed neighbourhood. Then $U_r=\mathcal C$.

Fix $1\le k<r$. In each chart the region where exactly the phases
in a $k$-element subset $I$ attain the minimum is given by
\[
 y_i=y_{i'}<y_j\qquad (i,i'\in I,\ j\notin I)
\]
and is nonempty and convex in these coordinates.
For example, subtract the mean from a vector equal to $-1$ on
$I$ and zero elsewhere, and multiply by a small positive number.

Over $\mathcal C$ the covering of $k$-element subsets of the phases is
connected. Indeed, the monodromy is $S_r$ in all three cases
(in Theorem~\ref{thm:braid}, use $B_r\to S_r$ and $\Csep\subseteq\Call$),
and this group acts transitively on these subsets.
Send each such subset to the path component of $U_k$ containing
its local region. This is well defined. Two charts at the same
field admit a smaller chart in their intersection, where the
continued branches agree up to relabelling, and the corresponding
regions meet there. The assignment is locally constant along the
covering and reaches every path component of $U_k$ by the choice
of $U$. There is therefore only one. For $k=r$ the conclusion
follows from connectedness of the manifold $\mathcal C$.
\end{proof}

The two endpoints of such a path between sectors are different
fields. A closed path in $U_1$ returns to the same minimizer. The loops
permuting distinct minima in Theorems~\ref{thm:permutation}
and~\ref{thm:braid} run in $U_r$.

\section{When two observations coincide}\label{sec:collisions}

A collision in the plane need not be a collision of stationary
points. We now keep every regularity and attraction condition of
Theorem~\ref{thm:braid} and allow two phases to agree at the observed
vertices. Write $j:\Csep\hookrightarrow\Call$ for inclusion and
$\varphi:\pi_1(\Call,h_*)\to S_r$ for phase monodromy. With labels
chosen at $h_*$ we have
\begin{equation}\label{eq:forget}
 \varphi\circ j_*=p\circ\beta,\qquad
 p:B_r\longrightarrow S_r,\qquad PB_r=\ker p ,
\end{equation}
since $p$ records the endpoints of the strands. Put
\[
 \exchanges=\langle[\ell_1],\ldots,[\ell_{r-1}]\rangle
 \ \le\ \pi_1(\Csep,h_*).
\]
We know $\beta(\exchanges)=B_r$. This leaves open how large $\exchanges$ is in
the fundamental group of the field manifold.

\begin{mainthm}[Relations after allowing collisions]\label{thm:split}
For either choice of index polynomial in Theorem~\ref{thm:braid},
the parameters can be chosen so that
\[
 \varphi|_{j_*\exchanges}:j_*\exchanges\xrightarrow{\ \simeq\ } S_r .
\]
Thus phase monodromy on $\Call$ has a group section. A word in
the specified field loops and their inverses contracts in $\Call$
exactly when its braid is pure. In particular,
\begin{equation}\label{eq:kernel}
 \ker(j_*|_\exchanges)=\exchanges\cap\beta^{-1}(PB_r),\qquad
 \beta(\ker j_*)=PB_r .
\end{equation}
For each $i$, inclusion sends the infinite cyclic summand generated
by $[\ell_i]$ in Corollary~\ref{cor:pure} onto a direct summand
of order two in $H_1(\Call;\Z)$.
\end{mainthm}

\subsection{A simply connected space of ordered frames}

Keep the same $M=r+3$ blocks, with the same vertices used for all
joining edges. Consider
\[
 \mathcal X=\{P\in\R^{M\times r}: P\tr P=I,\ P_{kj}\ge0\}.
\]
The columns have pairwise disjoint supports. Squaring each entry
identifies $\mathcal X$ homeomorphically with the space of $r$
ordered probability vectors on $M$ elements having pairwise
disjoint supports. The inverse takes nonnegative square roots.

A cell of $\operatorname{Hom}(K_r,K_M)$ assigns a nonempty set
$A_j$ of possible images to each source vertex $j$. Every choice
of one image per vertex must preserve adjacency
\cite[Definition~1.2]{bk}. Since the graphs are complete and
loopless, this says exactly that the $A_j$ are pairwise disjoint.
The closed cell is the product of the probability simplices on the
$A_j$, and shrinking the sets gives its faces. This is precisely
the space above, with the same face identifications. By \cite[Proposition~4.5]{bk} this
complex is homotopy equivalent to a wedge of $(M-r)$-spheres.
Here $M-r=3$, so $\mathcal X$ is path connected and simply connected.
Column permutations act freely since the columns are orthonormal.
The quotient map by this finite group is therefore a universal
covering and
\begin{equation}\label{eq:framespace}
 \pi_1(\mathcal X/S_r)\simeq S_r .
\end{equation}

\subsection{A common family of fields}

\begin{proof}[Proof of Theorem~\ref{thm:split}]
We choose the small parameters for two compact families at once.
First, on all of $\mathcal X$ set
\[
 D(P)_{jj}=\left(4\gamma\sum_{k=1}^M P_{kj}^4\right)^{1/4}.
\]
The sum lies in $[1/M,1]$ by Cauchy--Schwarz and unit length,
so $D$ and $D^{-1}$ are uniformly bounded. Disjoint supports
give $\gamma\sum_k(PD^{-1}X)_k^4=\frac14\sum_j X_j^4$ exactly,
including at changes of support.

Second, for each exchange path $U(t),Z(t)$ of
Section~\ref{sec:observe} retain $D$ from \eqref{eq:D} and replace
$\rho$ in \eqref{eq:visible} by a number $a$ between zero and $\rho$.
Thus
\begin{equation}\label{eq:shrink}
 \Omega_a=aZD,\qquad
 P_a=\begin{pmatrix}\Omega_a\\ U(I-\Omega_a\tr \Omega_a)^{1/2}\end{pmatrix}.
\end{equation}
At $a=0$ the two prescriptions agree since $P_0$ is $U$ with two
zero rows added on top. For all $a$ we have
$P_a(1)=P_a(0)R_i$ and the same endpoint rule for $D$ as before.
All exchanges have a common starting frame and scale at each $a$.

The quartic error for the second family is $O_{C^2}(a^2)$,
uniformly for $0\le a\le\rho$ with $\rho$ below a fixed small
bound. Thus Lemmas~\ref{lem:scale} and \ref{lem:correction} apply
on the union with error bounded by $C(c+\rho^2+\sqrt\delta)$.
Choose $\rho$, then $c>0$, then $\delta>0$ small enough for these
lemmas and for separation at $a=\rho$. For fixed $M$ the internal
weights are $1/2+O(c^2+\delta)$, the joining weights are
$\pm c+O(\delta)$ and all stationary magnetizations are
$O(\sqrt\mu)$ before subdivision. We can therefore impose
$|s_{kl}|<c/2$ and the neighbourhood condition of
Lemma~\ref{lem:pencil} uniformly in this same choice.
No separation estimate is needed for $a<\rho$.

Use \eqref{eq:controls}, the unique correction, and the fixed
subdivision of Lemma~\ref{lem:subdivide} on both families. This
gives continuous fields with one fixed vector of couplings in
$\{-1,1\}$. All positive fixed points remain nondegenerate and the
$r$ phases stay global and attracting. Transversality holds in
the ambient field space at every image point by the $u$ variations
of Lemma~\ref{lem:correction}, including at the zero rows.
The image lies in $\Call$ since the second family joins $h_*$ to
the image of the path connected first family. The field map on
$\mathcal X$ is invariant under column permutations by the closing
argument in Section~\ref{sec:loops}, since $D(PR)=R\tr D(P)R$.
It descends to
\[
 f:\mathcal X/S_r\longrightarrow\Call .
\]

As $a$ decreases from $\rho$ to zero, \eqref{eq:shrink} deforms
each $\ell_i$ through loops with a common moving base field.
Write $\lambda$ for the path of that field from $h_*$ to $h_0$.
At $a=0$ the path of frames closes in the quotient and gives a
loop $d_i$ based at the orbit of the initial frame.
Hence $j_*[\ell_i]$ is represented by following $\lambda$, then
$f\circ d_i$, then $\lambda$ in reverse. The same base point
change works for every $i$. By \eqref{eq:framespace} the image
of $f_*$ has at most $r!$ elements, so $|j_*\exchanges|\le r!$.
On the other hand, \eqref{eq:forget} sends these generators to
the adjacent transpositions. This proves the asserted isomorphism.

Its inverse followed by inclusion is a section of $\varphi$.
The first equality of \eqref{eq:kernel} follows by restriction of
\eqref{eq:forget} to $\exchanges$. For the second, every pure braid has
a preimage in $\exchanges$, which now lies in $\ker j_*$. The reverse
inclusion follows from \eqref{eq:forget} on the entire group.
Finally $j_*[\ell_i]$ has order two in the fundamental group.
Its homology class is still nonzero because the sign of $\varphi$
detects it. This character splits off the claimed summand.
\end{proof}

For example, $\ell_1^2$ has winding two in $\Csep$ and bounds
a disc in $\Call$. Every such disc must meet the set of fields
with coincident observations. Otherwise its image would lie in
$\Csep$, giving an extension of the boundary discriminant to the
disc with values in $\C^*$. This would force the winding to vanish. Throughout the disc
the full magnetization vectors of the phases remain distinct by
Lemma~\ref{lem:reduction}.

\section{Questions}

Every pure braid has a representative in $\Csep$ that contracts
in $\Call$ by Theorem~\ref{thm:split}. Other field loops with the same braid
can differ from that representative by an element of $\ker\beta$.
Does $j_*(\ker\beta)$ contain a nonidentity element? Equivalently,
does some field loop with pure braid remain noncontractible in
$\Call$?

The construction uses $O(r^2)$ vertices and many independently
adjustable fields. Can full permutation monodromy be attained by
varying fields on just $r+1$ vertices, the lower bound for
transverse coexistence in Theorem~\ref{thm:obstructions}?

What is the least cycle rank of a connected simple graph supporting
full $S_3$ monodromy under the conditions of
Theorem~\ref{thm:permutation} with seven positive fixed points?
What is the corresponding minimum for the full $B_3$ observation
in Theorem~\ref{thm:braid}? Theorem~\ref{thm:obstructions}
gives a lower bound of four in both cases. The constructions give
upper bounds of $72-52+1=21$ and $132-90+1=43$, respectively.

For $r>3$ the small-$\eps$ construction has $2^r-r$ local minima
above the optimum. Can one realize all braids on $r$ phases for
every $r$ with only $r$ local minima, all global and attracting?

\end{document}